\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}

\definecolor{sea}{HTML}{13536F}
\definecolor{rust}{HTML}{9D421C}
\definecolor{pale}{HTML}{E4EFF0}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\renewcommand{\arraystretch}{1.1}

\newcommand{\LK}{\operatorname{lk}}

\newcommand{\Kh}{\operatorname{Kh}}

\newcommand{\HFL}{\widehat{\mathit{HFL}}}
\newcommand{\HFK}{\widehat{\mathit{HFK}}}
\newcommand{\CFL}{\widehat{\mathit{CFL}}}
\newcommand{\red}{\widetilde{\Kh}}
\newcommand{\Td}{T_d}

\hypersetup{pdftitle={Khovanov homology and knot Floer homology detect the two-component two-strand torus links},pdfauthor={Eren Ercan}}
\title[Detection of two-strand torus links]{Khovanov homology and knot Floer homology\\ detect the two-component two-strand torus links}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{30 December 2026}
\begin{document}
\begin{abstract}
We prove that rational Khovanov homology detects $T(2,2d)$ for every nonzero integer $d$. Reduced Khovanov homology and bigraded knot Floer homology each suffice as well. For a two-component Floer thin link the rank of link Floer homology is four times the sum of the absolute values of the coefficients of the two-variable Alexander polynomial. At the minimum rank allowed by the linking number, the Torres formula puts one exponent of each coordinate in each residue class. The quadratic Jones coefficient bounds both component genera. A corrected cubic coefficient measures the squared distances of the exponents from the diagonal and bounds the genus after one orientation reversal.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\par\medskip\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.26\linewidth}>{\raggedright\arraybackslash}Xr@{}}
\toprule \textbf{Hypotheses} & \textbf{Conclusion} & \textbf{Proof}\\\midrule
$d\ne0$ & Reduced and unreduced Khovanov homology each detect $T(2,2d)$ over $\mathbb Z$ or any field. & \S\ref{detect}\\
$d\ne0$, coefficients in $\mathbb F_2$ or $\mathbb Q$ & Knot Floer homology detects the oriented link with a single Alexander grading. & \S\ref{detect}\\
Floer thin, linking number $d>0$, determinant $2d$ & Bounds for both component genera and the genus after reversing one orientation. At quadratic equality the cubic term tests for $T_d$. & \S\ref{jones}\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip
\section{Detection}
Write $\Td$ for the oriented closure of $\sigma_1^{2d}$. We work in $S^3$. Call a link Floer thin if $\HFL$ is supported in one value of $M-\sum A_i$, where $M$ is the link Maslov grading and $A_i$ are the Alexander gradings. For reduced Khovanov homology use $j-2i$, with $i$ the homological grading and $j$ the quantum grading.

\begin{maintheorem}\label{Khdet}
Let $d\ne0$. If the Jones polynomial of $L$ equals that of $\Td$ and $\red(L;\Q)$ is thin at one marked component, then $L$ is isotopic to $\Td$. Each of reduced and unreduced bigraded Khovanov homology detects $\Td$ over $\Q$, over $\mathbb Z$ and over every field.
\end{maintheorem}
\begin{maintheorem}\label{FKdet}
If $\HFK(L)\cong\HFK(\Td)$ as bigraded vector spaces, then $L$ is isotopic to $\Td$. Here $d\ne0$, the coefficients are $\mathbb F_2$ or $\Q$, and the Alexander grading is the single grading of knotification.
\end{maintheorem}

Binns and Martin proved detection by multigraded link Floer homology for all $d$ and by knot Floer homology for the orientation bounding an annulus \cite[Theorems 3.1 and 3.2]{BM}. For the braid orientation, Binns and Dey reached $d=4,5$ for knot Floer homology and integral Khovanov homology \cite[Sections 7 and 9]{BD}. We use their reduction for Theorem~\ref{FKdet}. The argument for Theorem~\ref{Khdet} treats the components as arbitrary knots.

By mirroring suppose $d>0$. Normalize the Jones polynomial by $V_U=1$ for the unknot and
\[
 t^{-1}V_+-t V_-=(t^{1/2}-t^{-1/2}) V_0,\qquad
 v_j(L)=[h^j]V_L(e^h).
\]
The following result uses less than the full Jones polynomial. For rational link Floer homology we take the coherent orientations of \cite[\S3.2]{D}, as in \cite[\S9]{BD}.
\begin{maintheorem}\label{mom}
Suppose $L=K_1\cup K_2$ is Floer thin, $\LK(K_1,K_2)=d>0$ and $\det L=2d$. Then
\[
 v_2(L)\ge v_2(\Td).
\]
Equality holds exactly when both components are unknotted. In this case $v_3(L)\ge v_3(\Td)$, with equality exactly for $\Td$.
\end{maintheorem}

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Data for a Floer thin two-component link & Consequence\\\midrule
Linking number $d>0$ & $\det L\ge2d$\\
Equality & Each coordinate occurs once modulo $d$\\
Also $v_2(L)=v_2(\Td)$ & The exponents form a permutation of $d$ consecutive values\\
Also $v_3(L)=v_3(\Td)$ & The permutation is the identity\\
\bottomrule
\end{tabular}
\end{center}
Here $\det L=|V_L(-1)|$. The claims about exponents refer to the centered two-variable Alexander polynomial $\Delta_L(X,Y)$. For $d>0$ choose its sign so that $\Delta_L(1,1)=d$.

\section{The rank of a thin link}\label{tiles}
We need the following consequence of the decomposition of Ozsv\'ath and Szab\'o \cite[\S12.1]{OS}. A unit square means four generators, one at each corner in Alexander bidegree. Its center is the average of the four corners. We count generators with multiplicity.

\begin{proposition}\label{squares}
For a Floer thin two-component link the multiset of Alexander bidegrees of $\HFL$ partitions into unit squares. The absolute value of the coefficient of $X^aY^b$ in $\Delta_L$ counts squares centered at $(a,b)$. In particular
\begin{equation}\label{rank}
  2\det L=\dim\HFL(L)=4\|\Delta_L\|_1\ge4|\LK(K_1,K_2)|.
\end{equation}
\end{proposition}
\begin{proof}
We give the argument at the level of filtered complexes to specify where thinness enters. Use the reduced filtered model of $\CFL$ obtained by cancelling all differentials preserving both filtrations. Its underlying vector space is $\HFL$. Write $M=x+y+c$ at bidegree $(x,y)$. The remaining differential lowers $M$ by one and increases neither coordinate. It therefore consists of a horizontal and a vertical arrow, each of length one.

Such a complex splits as squares and alternating paths between consecutive diagonals, by the decomposition preceding \cite[Theorem 12.1, proof]{OS}, also \cite[Proposition 6.1]{BD}. In brief, wherever the composite of the two arrows is nonzero it splits off a free square. Indeed the exterior algebra on the two arrows is Frobenius, and the submodule generated by a homogeneous vector with nonzero composite is free of rank one. A retraction can be taken homogeneous by taking its degree-zero part. Once the composites vanish, the images lie in the common kernel. Choose graded complements to the images in that kernel and to the kernel in the space. What remains besides dots is a representation of a disjoint union of finite paths, with sources on one diagonal and targets on the next. The interval decomposition gives the asserted paths.

Forgetting the second filtration gives the filtered knot complex of $K_1$, shifted by $\LK/2$ in Alexander degree, tensored with the two-dimensional space in Maslov degrees $0,-1$ with no filtration difference. Interchange the coordinates for $K_2$. We use the filtered statement of \cite[Proposition 7.1 and proof of Theorem 12.1]{OS}, with the usual signs over $\Q$ as in \cite[\S\S2,6,9]{BD}. Recall how it pairs the paths. In one filtration a reduced complex splits into arrows of positive filtration length and single generators. The lengths, starting filtrations and Maslov degrees of the arrows are determined by filtered chain homotopy type, for instance by the ranks on homology of the inclusions of sublevels.

\smallskip
\noindent\emph{Paths with $2l$ vertices.}
Suppose the path has $l$ horizontal edges. It has vertices
\[
  (u-i,v+i),\quad (u-i-1,v+i),\qquad 0\le i<l .
\]
Cancelling the $l-1$ vertical edges after forgetting the second filtration leaves one arrow from $u$ to $u-l$. Forgetting the first gives a contractible complex. Only paths of this type give finite arrows in the first filtration. For the same $u,l$ these arrows occur in pairs with starting Maslov degrees differing by one, by the tensor factor above. Since the starting degree is $u+v+c$, we can pair the paths by translating one vertically by one. Matching horizontal edges in the pair gives $l$ squares. The other orientation interchanges the coordinates.

\smallskip
\noindent\emph{Paths with an odd number of vertices.}
Each contributes one generator to total homology. There are two such paths, in homology degrees $0,-1$. Their surviving first filtrations have a common value $a$, and their surviving second filtrations a common value $b$, again by the tensor factor. A path with one more source than target has sources
\[
      (a-i,b-l+i),\quad 0\le i\le l,
\]
and targets $(a-i-1,b-l+i)$ for $0\le i<l$. Indeed the two extreme sources survive when one forgets one filtration at a time. Its homology has degree $a+b+c-l$. The reflected path with one more target has degree $a+b+c+l$. A dot is allowed at $l=0$. Thus the two paths have consecutive parameters $l,l+1$ and the same type, allowing the dot in either type. For the source type take the $l+1$ shorter-path sources as upper right corners. The lower left corners are precisely the longer-path targets. The other corners are the longer-path sources together with the shorter-path targets, counted with multiplicity. Reflection gives the target type.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.72,draw=sea,>=Stealth]
\begin{scope}
\foreach \i in {0,...,2}{
  \draw[thick,->] (-\i,\i)--(-\i-1,\i);
  \draw[thick,rust,->] (-\i,\i-1)--(-\i-1,\i-1);
}
\foreach \i in {1,2}{
  \draw[thick,->] (-\i,\i)--(-\i,\i-1);
  \draw[thick,rust,->] (-\i,\i-1)--(-\i,\i-2);
}
\node at (-1.5,-1.65) {\small Two even paths};
\end{scope}
\begin{scope}[xshift=6.1cm]
\foreach \i in {0,...,2}{
   \draw[fill=pale,thick] (-\i,\i) rectangle (-\i-1,\i-1);
   \fill[rust] (-\i-.5,\i-.5) circle (.09);
}
\foreach \i in {1,2}{\node[fill=white,inner sep=1pt] at (-\i,\i-1) {\scriptsize$2$};}
\node at (-1.5,-1.65) {\small Three unit squares};
\end{scope}
\begin{scope}[xshift=12.2cm]
\foreach \i in {0,1}{
   \draw[thick,->] (-\i,\i)--(-\i-1,\i);
   \draw[thick,->] (-\i-1,\i+1)--(-\i-1,\i);
}
\foreach \i in {0,1,2}{
   \draw[thick,rust,->] (-\i,\i-1)--(-\i-1,\i-1);
   \draw[thick,rust,->] (-\i-1,\i)--(-\i-1,\i-1);
}
\node at (-1.5,-1.65) {\small Two odd paths};
\end{scope}
\end{tikzpicture}
\caption{Both pairs give the same multiset of Alexander bidegrees. The two shared corners each have multiplicity two. Only the multiplicities enter the Euler characteristic.}
\end{figure}
A square centered at $(a,b)$ contributes
\[
 \pm X^aY^b (X^{1/2}-X^{-1/2})(Y^{1/2}-Y^{-1/2})
\]
to the Euler characteristic. All corners at one bidegree have the same Maslov degree. In particular copies with the same center have the same sign. Dividing by the two binomials gives the coefficient assertion by the link Floer Euler formula \cite{OS}. Evaluating the Euler characteristic at $X=Y=-1$ takes the rank in absolute value since $M-x-y$ is constant. Its absolute value is $4|\Delta_L(-1,-1)|=2\det L$ by the one-variable specialization. Evaluation of $\Delta_L$ at $(1,1)$ finishes the proof.
\end{proof}

\section{A permutation of the Alexander exponents}
Put $I_d=\{-(d-1)/2,\ldots,(d-1)/2\}$ in steps of one and $D_d(X)=\sum_{j\in I_d}X^j$. Use $\nabla$ for the Conway polynomial with $\nabla_U=1$ and $\nabla_+-\nabla_-=z\nabla_0$. Write $a_j=[z^j]\nabla$. The centered specializations for $d>0$ are
\begin{equation}\label{spec}
 \Delta_L(X,1)=D_d(X)\Delta_{K_1}(X),\qquad
 \Delta_L(t,t)=\nabla_L(t^{1/2}-t^{-1/2})/(t^{1/2}-t^{-1/2}).
\end{equation}
The first is Torres' formula \cite{T}, with its analogue for $K_2$. The second is the one-variable Alexander specialization. Symmetry centers both expressions and the value $d$ fixes the sign. For $\Td$ one has $\Delta_{\Td}=D_d(XY)$, for instance by the two-strand torus link formula.

\begin{lemma}\label{proj}
Under the hypotheses of Theorem~\ref{mom}, $\Delta_L$ is a sum of $d$ positive monomials. Write $(x_i,y_i)$ for their exponents. Each coordinate runs once through the classes of $(d-1)/2+\mathbb Z$ modulo $d$. Moreover
\begin{equation}\label{var}
  \sum_i x_i^2-\sum_{j\in I_d} j^2=2d\,a_2(K_1)\ge0,
\end{equation}
and similarly for $y$. Equality for a coordinate holds exactly when the corresponding component is unknotted.
\end{lemma}
\begin{proof}
Equality in \eqref{rank} forces all nonzero coefficients to be positive. After a simultaneous shift to integral exponents in the first coordinate, reduce the first formula in \eqref{spec} modulo $X^d-1$. Multiplication of $1+\cdots+X^{d-1}$ by a Laurent polynomial of value one at one leaves it unchanged in this quotient. Thus each residue occurs once. This also rules out any multiplicity. Each member of $I_d$ uniquely minimizes the absolute value in its residue class. The identity follows by taking the second derivative at $h=0$ after putting $X=e^h$, since $\Delta_K(e^h)=1+a_2(K)h^2+O(h^4)$.

In the equality case every first coordinate of $\HFL$ is at most $d/2$ by Proposition~\ref{squares}. Forgetting the second component gives a spectral sequence in fixed first coordinate to $\HFK(K_1)$ shifted by $d/2$ and doubled. Knot genus detection therefore gives $g(K_1)=0$. The converse follows from \eqref{var}.
\end{proof}

\begin{lemma}\label{diag}
If both components are unknotted in Lemma~\ref{proj}, then
\begin{equation}\label{distance}
      a_3(\Td)-a_3(L)=\tfrac12\sum_i(x_i-y_i)^2 .
\end{equation}
Equality of the two Conway coefficients forces $L=\Td$.
\end{lemma}
\begin{proof}
By \eqref{spec}, $2a_3(L)=\sum_i(x_i+y_i)^2$. The two lists are permutations of $I_d$, so subtracting from $\sum_{j\in I_d}4j^2$ gives \eqref{distance}. If $x_i=y_i$ for all $i$, every square lies on the diagonal in the sense that its center does. Thus the maximum of $A_1-A_2$ is one. Reversing the second orientation makes this the maximum total Alexander degree. The link genus formula \cite{OSN,BD} gives maximum Euler characteristic zero. The linking number is nonzero, so a bounding surface without closed components must be connected. It is an annulus. Its core is an unknot and the framing is fixed by the linking number. Restoring the orientation gives $\Td$, as in \cite[\S3]{BM}.
\end{proof}

\section{What the Jones polynomial determines}\label{jones}
For a knot $K$ one has $v_0=1$, $v_1=0$, $v_2=-3a_2(K)$. For a two-component link $L$ with signed linking number $d$ one has $v_0=-2$ and $v_1=-3d$. To see these formulas directly, use
\begin{equation}\label{Jones}
       V_+=e^{2h}V_-+(e^{3h/2}-e^{h/2})V_0 ,
\end{equation}
where the subscript $0$ on the right denotes the oriented smoothing. The constant term for $m$ components is $(-2)^{m-1}$. The linear term is unchanged by a knot crossing change and increases by $-3$ from a negative to a positive mixed crossing. At a knot crossing the quadratic difference is the linear coefficient of the smoothing, hence $-3$ times its linking number. The Conway skein relation gives the stated knot formula by unknotting.

\begin{lemma}\label{jet}
For two components and $d>0$,
\begin{align*}
 v_2(L)-v_2(\Td)&=6(a_2(K_1)+a_2(K_2)),\\
 v_3(L)-v_3(\Td)&=-3(a_3(L)-a_3(\Td))\qquad\text{if both components are unknotted}.
\end{align*}
\end{lemma}
\begin{proof}
At a mixed crossing the smoothing is a knot $K$. The quadratic difference in \eqref{Jones} is $2v_1(L_-)+2v_0(L_-)+1$, a function only of $\LK(L_-)$. Summing over mixed changes from the split union to $L$ gives a term depending only on the final linking number, since every function on the integer edges has a discrete primitive. The split polynomial is $-(e^{h/2}+e^{-h/2})V_{K_1}V_{K_2}$. This proves the first identity.

With unknotted components, $v_2(L_-)$ also depends only on its linking number, by the same argument including zero and negative linkings. In the cubic difference the only term depending on the smoothing is $v_2(K)=-3a_2(K)$. Since $a_3(L_+)-a_3(L_-)=a_2(K)$, the quantity $v_3+3a_3$ changes by a function of the linking number alone. Start both links at the two-component unlink.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mom}]
By Lemmas~\ref{proj} and \ref{jet} the quadratic difference is nonnegative and vanishes exactly for unknotted components. Then Lemmas~\ref{diag} and \ref{jet} give
\[
                  v_3(L)-v_3(\Td)=\frac32\sum_i (x_i-y_i)^2
\]
with the asserted equality case.
\end{proof}

\begin{theorem}\label{genus}
Under the hypotheses of Theorem~\ref{mom}, put
$B_j=v_j(L)-v_j(\Td)$ and $g_i=g(K_i)$. Let $g_-$ be the least
genus of a connected Seifert surface after reversing one component.
Then
\begin{align*}
 B_2 &\ge \frac6d\sum_{i=1}^2 g_i(g_i+d-1),\\
 B_3-dB_2+2\big(v_3(K_1)+v_3(K_2)\big)
     &=\tfrac32\sum_i(x_i-y_i)^2\ \ge\ 3g_-^2 .
\end{align*}
In particular among links with unknotted components the cubic
difference alone bounds $g_-$, even without the Jones polynomial
in higher degrees.
\end{theorem}
\begin{proof}
In the first component the spectral sequence of Lemma~\ref{proj}
requires a corner at first coordinate $d/2+g_1$. Thus some center
has first coordinate at least $(d-1)/2+g_1$. When $g_1>0$ that
center and its negative are distinct. Relative to the least
absolute representatives they contribute at least
$2g_1(g_1+d-1)$ in excess squared length. Every other contribution
is nonnegative. Apply \eqref{var} in both coordinates and use
Lemma~\ref{jet}.

For the cubic calculation write $A=a_2(K_1)+a_2(K_2)$. In a
mixed crossing change the increment of $v_3+3a_3$ differs from
the corresponding increment with unknotted components by
$2\cdot 6A$, from the $2v_2(L_-)$ term of \eqref{Jones}.
At linking number zero start with the split union. Its Conway
polynomial vanishes and its cubic Jones coefficient is
$-2(v_3(K_1)+v_3(K_2))$. Summing gives
\[
 B_3+3\big(a_3(L)-a_3(\Td)\big)
           =12dA-2\big(v_3(K_1)+v_3(K_2)\big).
\]
By \eqref{spec} and \eqref{var},
$2(a_3(L)-a_3(\Td))=4dA-\sum_i(x_i-y_i)^2$.
Substitution gives the identity. The largest reversed total
Alexander degree is $1+\max_i(x_i-y_i)$ by the squares. It is
also $1+g_-$ by the genus formula used in Lemma~\ref{diag}.
For $g_->0$ central symmetry gives both extreme differences
$g_-$ and $-g_-$, proving the bound.
\end{proof}

\section{The two detection arguments}\label{detect}
\begin{proof}[Proof of Theorem~\ref{Khdet}]
The value at one gives two components and the linear term gives linking number $d$. Also $\det L=2d$. We explain the passage from reduced Khovanov thinness to Floer thinness. Take the pointed complex of Dowlin \cite[Definition 3.4]{D}, marking each component once. On every resolution the minus module is free over the variable at the first mark. Indeed the other circle variables satisfy $X_j^2=X_1^2$ and can each be reduced to powers zero and one. Thus the first two-term factor gives the ordinary reduced complex, by setting $X_1=0$, up to shift. Filtering by the second factor now starts with two copies of reduced homology whose shifts differ by $(1,2)$ in $(i,j)$. They have the same $j-2i$. The pointed homology is thin. Dowlin's spectral sequence \cite[Theorem 1.6]{D} gives thinness for knot Floer homology of the mirror. Equivalently apply the argument to the mirror diagram, using duality for reduced Khovanov homology. The single Alexander grading sums the link gradings and the Maslov shift is constant, so $L$ is Floer thin. Theorem~\ref{mom} applies.

For the detection statements, the graded Euler characteristic gives the Jones polynomial. The reduced theory of $\Td$ is thin over every field, by the alternating diagram or the skein proof in \cite{MO}. Its unreduced homology lies on the two adjacent diagonals one step to either side. Conversely the based exact sequence has subcomplex and quotient the reduced complex shifted by $-1$ and $+1$ in quantum grading, respectively. Its connecting map moves $(i,j)$ in reduced gradings by $(1,2)$. For each occupied reduced diagonal, the lowest homological degree on it contributes to the subcomplex side and the highest to the quotient side, since the incoming or outgoing connecting map vanishes there. Thus unreduced support in the two stated diagonals forces reduced thinness. Over a field of positive characteristic the universal coefficient theorem gives the requisite rational support. The integral assertion follows by tensoring with $\Q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{FKdet}]
By Binns and Dey \cite[Lemma 7.4 and its proof]{BD}, $L$ consists of two unknots of linking number $d$. Indeed the top Maslov grading is $1/2$, so the spectral sequence to the homology of the connected sum of copies of $S^1\times S^2$ permits at most two components, and the half-integral grading forces two. The Conway coefficient then gives $d$. The exclusion of the extra horizontal and vertical summands in that lemma gives unknottedness. This is the step for which we use the absolute Maslov grading. The given homology is thin of rank $4d$. Its Euler characteristic in the single Alexander grading gives the same centered $\Delta_L(t,t)$ as for $\Td$, since the nonzero linking number fixes the sign. Thus the determinant is $2d$ and $a_3(L)=a_3(\Td)$. Lemma~\ref{diag} finishes the proof.
\end{proof}

\smallskip
The last proof can also be read directly on the squares in \cite[Lemma 7.4]{BD}. The dot and the three-vertex path there count as one square. Torres fixes the two lists of coordinates, while $\Delta_L(t,t)$ fixes the list of sums. Equality in the rearrangement inequality forces the two lists into the same order.

\medskip
\noindent\textbf{Question.} Which Floer thin two-component links satisfy $\det L=2|\LK(K_1,K_2)|$?

\end{document}